\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=27mm,bottom=26mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,fancyhdr,hyperref}
\definecolor{ink}{HTML}{15334A}
\definecolor{lake}{HTML}{006660}
\hypersetup{colorlinks=true,urlcolor=lake,linkcolor=lake,citecolor=lake,pdfauthor={Daniel Cahill},pdftitle={Two exponents determine power-symmetry in rings}}
\newtheorem{thm}{Theorem}

\newtheorem{prop}[thm]{Proposition}
\newcommand{\Z}{\mathbb Z}

\newcommand{\F}{\mathbb F}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\ai}{\par\medskip\noindent\textbf{Author and AI contributions.}
Daniel Cahill directed the research. OpenAI's ChatGPT developed the proofs, checked the arguments, drafted the manuscript and wrote the accompanying Lean proofs.}
\allowdisplaybreaks[2]
\begin{document}
\thispagestyle{plain}
\noindent{\color{lake}\small\textsc{Mathematics}\hfill 30 December 2026}\par
\vspace{2pt}\hrule\vspace{14pt}
{\raggedright\LARGE\bfseries\color{ink}Two exponents determine power-symmetry in rings\par}
\medskip\noindent{\large Daniel Cahill}\par\medskip

\begin{abstract}
In an associative unital ring, let $S_k$ denote the condition that $a^kbc=0$ implies $a^kcb=0$ for every triple of elements. We prove that the exponents for which this holds are closed under addition. Thus $S_2$ and $S_3$ together imply every $S_k$ with $k\ge2$. More generally, an interval graph determines exactly which exponents follow from an arbitrary family of these conditions. Its closure operation is Arf closure.
\end{abstract}
\section{The finite intersection}
We write $R\in S_k$ for the condition in the abstract, with $k\ge1$. Following Grau Ribas \cite[Definitions 3.1 and 9.1]{GR}, put $S_\infty=\bigcap_{k\ge2}S_k$. Proposition 9.2 there reduces this intersection to prime indices. We answer both explicit finite-intersection questions of \cite[\S11(1)]{GR}.

\begin{thm}\label{main}
For all positive $r,s$ one has $S_r\cap S_s\subseteq S_{r+s}$. In particular
\[
 S_\infty=S_2\cap S_3.
\]
\end{thm}
\begin{proof}
Membership in $S_r$ gives reversibility, $uv=0\Rightarrow vu=0$, by setting $a=1$. Hence every cyclic rotation of a zero product vanishes. Put $x=a^r$ and $y=a^s$. Starting with the premise for $r+s$, we obtain
\[
 xybc=0\ \Longrightarrow\ ybcx=0\
 \Longrightarrow\ ycxb=0\ \Longrightarrow\ xbyc=0\
 \Longrightarrow\ xycb=0.
\]
The second implication uses $S_s$ on $b,cx$. The third rotates after $yc$, and the fourth uses $S_r$ on $b,yc$. This proves addition. Starting with $2,3$ and adding $2$ repeatedly gives every integer at least two. The reverse inclusion follows from the definition.
\end{proof}
No single index $k\ge2$ suffices. Indeed choose a prime not dividing $k$ and apply the divisibility criterion of \cite[Theorem 7.3]{GR}. In particular we have not inserted the exponent one into the definition of $S_\infty$.

\section{Implications between intersections}
For $A\subseteq\Z_{>0}$ let $S_A=\bigcap_{r\in A}S_r$, taking the empty intersection to be all associative unital rings. Join two distinct vertices of $\{0,\ldots,m\}$ if their distance is in $A$. Denote this graph by $G_m(A)$.
\begin{thm}\label{graph}
For $m\ge1$, the inclusion $S_A\subseteq S_m$ holds precisely when $0$ and $m$ are connected in $G_m(A)$. Whenever inclusion fails there is a finite separating ring.
\end{thm}
\begin{proof}
Suppose there is a path. Then $A$ is nonempty and every ring in $S_A$ is reversible. For fixed $a,b,c$ write $W_d=a^{m-d}ba^dc$. For $r\in A$ and $0\le d\le m-r$, let $u=a^{m-d-r}b$ and $v=a^dc$. The zero conditions on $W_d=a^ruv$ and $a^rvu$ are equivalent by $S_r$ applied in both directions. A cyclic rotation takes the latter word to $W_{d+r}$. At the endpoints $W_0=a^mbc$ and $W_m=ba^mc$, which rotates to $a^mcb$. This proves the forward path implication.

For the converse, if $A$ is empty use $M_2(\F_2)$, where $E_{11}E_{21}=0$ and $E_{21}E_{11}\ne0$. Otherwise suppose the component $Q$ of zero omits $m$. In particular $1\notin A$. Adapt the monomial construction of \cite[\S7]{GR} as follows. In degree $N=m+2$ of $\F_2\langle x,y,z\rangle$, consider words with $m$ copies of $x$ and one each of $y,z$. Let $\delta$ be the number of $x$'s strictly between $y$ and the next $z$ in cyclic order. Kill precisely those words of this multidegree with $\delta\in Q$, and kill all words above degree $N$. The span of the indicated words is an ideal, since a further letter takes a top-degree relation above the cutoff. The remaining monomials form a basis of a finite ring.

Every element with constant term one is a unit by nilpotence of the positive-degree ideal. For two nonzero nonunits with lowest degrees $i,j$, a product cannot vanish if $i+j<N$. Each concatenation in the lowest term has a unique split at position $i$. If $i+j>N$ both orders vanish. At equality the product vanishes precisely when every supported concatenation is killed, a property invariant under rotating the two blocks. This proves reversibility, including units by cancellation.

Fix $r\in A$ and suppose $\alpha^r b c=0$. Zero factors are immediate. For a unit $\alpha$ cancel and reverse. For a unit $b$ rotate to $bc\alpha^r=0$, cancel and reverse. For a unit $c$ cancel, reverse, append $c$ and rotate. Thus we may assume nonzero nonunits with respective lowest degrees $e,j,l$. As above, $re+j+l<N$ is impossible by unique splitting at fixed block lengths, and $re+j+l>N$ is immediate. At equality every concatenation of the $r+2$ lowest support blocks must be killed. A supported word of $\alpha_e$ containing $y$ or $z$ could be used $r\ge2$ times, contradicting the required multidegree. Thus $\alpha_e=x^e$.

For supported words $u,v$ of $b_j,c_l$, switching $x^{re}uv$ to $x^{re}vu$ preserves the gap if both marked letters are in one block. Otherwise it increases or decreases the gap by $re$. The $e$ monotone steps of size $r$ between the gaps stay in $[0,m]$, hence the new gap also lies in $Q$. This proves $S_r$ for arbitrary polynomial elements. Finally $x^myz$ vanishes and $x^mzy$ survives, since their gaps are $0,m$. This separates $S_m$.
\end{proof}

\section{The closure and its lattice}
Adjoin zero to the set of connected endpoints and call the result $C(A)$. Use the Arf operation \cite{Arf} also for submonoids without a cofiniteness condition.
\begin{prop}
$C(A)$ is the least subset of $\Z_{\ge0}$ containing $0,A$ and closed under $x+y-z$ when $x,y\ge z$ and all three arguments belong to the subset.
\end{prop}
\begin{proof}
A single step gives each member of $A$. Concatenate paths to $x$, backwards from $x$ to $x-z$ using a translate of the path to $z$, and from $x-z$ to $x-z+y$ using a translate of the path to $y$. They stay in the required interval.

Conversely, for any closed $T$ containing zero we show by strong induction on $m$ that connection by positive steps in $T$ forces $m\in T$. The case $m=0$ is immediate. A path for positive $m$ gives a least positive $d\in T$ with $d\le m$. Put $T'=\{t-d:t\in T,\ t>0\}$. This contains $0,d$ since $2d\in T$, and lifting the three arguments by $d$ proves closure. Represent vertices up to $m-d$ by themselves, and other incident vertices $v$ by $v-d$. Every edge $u<v$ has $u\le m-d$, $v\ge d$. In the shorter interval $u$ reaches $v-d$ by a step of length $(v-u)-d$ or equality. If $v$ itself lies in the shorter interval, one more step $d$ reaches it. The path thus connects zero to $m-d$ by lengths in $T'$. Induction gives $m-d\in T'$, as needed. Apply this to any closed superset of $A$ containing zero.
\end{proof}
Consequently $S_A\subseteq S_B$ precisely when $B\subseteq C(A)$, or equivalently $C(B)\subseteq C(A)$. Within the intersection-defined family, meets correspond to closing unions of exponent sets and joins to intersecting the closed sets, omitting zero as an index. For instance $3,5$ force $7$ by $0,5,2,7$.

For finite set-theoretic unions the exact test is
\[
 \bigcup_i S_{A_i}\subseteq\bigcup_j S_{B_j}
 \quad\Longleftrightarrow\quad
 \forall i\ \exists j\quad B_j\subseteq C(A_i).
\]
Indeed if an $i$ has no such $j$, take a product of separating rings, one for each $j$. All factors satisfy $S_{A_i}$ and a failed identity in any factor lifts by setting the other coordinates to zero. For an empty right union use the one-element ring. Distributivity now handles finite expressions. These conventions do not identify set union with the join of arbitrary quasivarieties.

\paragraph{Formal scope.} The accompanying Lean 4 proof verifies Theorem~\ref{main} for arbitrary rings. The graph and closure results are proved here in ordinary mathematics.
\ai

\par\medskip\noindent\textbf{AI tools.} OpenAI GPT-6.2 Astra and GPT-6.3 Astra were used in research, proof development, formalization, verification and manuscript writing. The accompanying Lean verification covers the precise formal statements documented in the proof project; independent human peer review is not claimed.
\end{document}